\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,longtable,array}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Linchpin Theorems},pdfauthor={}}
\newtheorem{linchpin}{Statement}[section]
\newtheorem{proposition}[linchpin]{Proposition}
\newtheorem{lemma}[linchpin]{Lemma}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\adiff}{\operatorname{adiff}}
\providecommand{\dotminus}{\dot{-}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\status}[1]{\par\smallskip\noindent\textit{Status.} #1\par\smallskip}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Linchpin Theorems}
\author{}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A proof assistant checks a formal proposition. It does not check that the
proposition expresses the mathematics that its author intended. This
distinction becomes pressing when large bodies of mathematics are
autoformalized. We propose the use of \emph{linchpin theorems}: statements
whose meanings can be audited with relatively little mathematical
infrastructure, and whose proofs connect them to substantial results.
Examples range from sphere packing and the classification of Lie algebras
to regularity theory, the Weil conjectures, and computational complexity.
Some linchpins are equivalent reformulations. Others are consequences,
or stronger conjectures. We specify the direction of each implication and
the background theorems used in the connection. A linchpin is an instrument
of audit, not an end in itself. A proof that bypasses the mathematics under
audit can expose a weakness of the instrument.
\end{abstract}

\section{Introduction}

The conclusion of a long formal proof can be difficult to read. A theorem
about varieties, manifolds, or automorphic representations may depend for
its meaning on hundreds of definitions. A human auditor who wishes to
know whether an autoformalization has proved the intended theorem must
look beyond the final line. The definitions, conventions, and hypotheses
are part of the claim.

A small trusted kernel addresses a different problem. It checks that the
formal conclusion follows from the formal premises. It cannot determine
whether a definition of a smooth variety, a packing, or a computation
captures the intended concept. A translation error may leave a well-typed,
provable proposition. Autoformalization therefore increases the value of
statements whose mathematical meanings are easy to inspect. Pollack
\cite{Pollack} makes this distinction between checking a derivation and
understanding the informal meaning of its conclusion.

We call such a statement a \emph{linchpin} when it is chosen to audit a
specified body of mathematics. A useful linchpin has a short statement,
few prerequisites for understanding that statement, and a documented
connection with the theorem under audit. It may involve only finite
counting or polynomial equations. These are useful features, not
requirements. An intelligible statement about continuous maps may serve
better than an opaque encoding by natural numbers.

The intended arrangement is as follows. A substantial theorem \(T\) is
formalized, and a statement \(L\) is derived from it. A human checks the
meaning of \(L\), while the proof assistant checks its derivation from
\(T\) and the supporting library. The bridge from \(T\) to \(L\) must itself
be included in the formal development. This reduces the amount of
specialized language at the point of human inspection. It does not
eliminate the need to examine premises, axioms, or dependencies.

Autoformalization by language models is already an active subject
\cite{Autoformalization}. Our concern here is the mathematical
interface presented to an auditor, independently of the method
used to produce the formal text.

We use the word \emph{linchpin} informally. It describes a role in an audit,
not a new logical property of propositions. In particular, a consequence
does not recover all the content of its source. Several consequences may
be needed to test different parts of a development. Nor does a citation
establish that a theorem is indispensable to a proof. A published proof
may use a theorem that another proof avoids.

Linchpins are not ends in themselves. Suppose that a proposed linchpin
for a deep theorem acquires a proof that bypasses that theorem, whether
by a human argument or by autoformalization. The new proof may be valuable
mathematics. For the proposed audit, however, it shows that the linchpin
did not serve its purpose. One should then seek a better linchpin. It would
be a mistake to protect the choice of statement at the expense of the
purpose for which it was chosen.

There are four kinds of connection in this paper.
An \emph{equivalent reformulation} satisfies \(T\Longleftrightarrow L\),
using specified background results.
A \emph{downstream consequence} satisfies \(T\Longrightarrow L\);
we make no converse claim.
A \emph{stronger conjectural formulation} implies the conjecture under
discussion, without a known reverse implication.
Finally, some theorems already have suitable statements and require no
reformulation. Equivalence is always relative to established
background mathematics. A short reduction can use a substantial
representation theorem. We identify these inputs rather than include
their cost in the word \emph{elementary}.

For open problems, these statements are proposals for a future audit,
as well as ways of isolating the content of the conjecture. We do not
give new proofs of the underlying deep results. The contribution is the
selection of statements, their precise elementary forms, and the
connections between them. The arguments below are mathematical
reductions; they have not been checked in a proof assistant.

\subsection*{Prior work and challenge theorems}
Validation by consequences has a substantial history in formal methods.
Rushby \cite[\S2.3.2]{Rushby} proposes \emph{formal challenges}: putative
theorems that should follow if a specification expresses its intended
meaning. Madlener, Smetsers, and van Eekelen \cite{Madlener} use the term
\emph{challenge theorems} in a published validation of a storm-surge
barrier's control system. A challenge may test a single expected property.
The term requires neither broad coverage of the specification nor a
mathematically elementary statement.

Linchpins adapt this practice to the audit of substantial mathematics,
with particular emphasis on the simplicity of the statement and the
amount of mathematical content retained. These are additional aims,
not a disjoint classification of statements. The single-curve
Sato--Tate statement in \S\ref{sec:st} and the filling inequality in
\S\ref{sec:almgren} are close to challenge theorems: each tests a
restricted part of its source. The family version in \S\ref{sec:st},
however, recovers the full non-CM Sato--Tate theorem over \(\Q\).
Allowing all ambient dimensions in the filling inequality still tests
only a particular application of Almgren regularity.

A close precedent within formalized mathematics is Topaz's account of
the Liquid Tensor Experiment \cite{Topaz}. Proved examples and
characterizations make its definitions accessible for inspection and
guard against unintended trivializations. More recently, implication
probes have been proposed for evaluating autoformalizations
\cite{MohammadSheikh}. Our contribution is the selection and analysis
of mathematical statements for this purpose, with explicit bridges and
limits on what each statement audits. We make no claim to originate
validation by consequences.

\subsection*{Guide to the examples}
The source theorem and the strength retained by each proposed linchpin
are listed below. The Almgren example is deliberately included as a
provisional choice: it illustrates the distinction between a documented
dependency and a convincing audit of a theorem's full strength.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}
 >{\raggedright\arraybackslash}p{.39\textwidth}
 >{\raggedright\arraybackslash}p{.29\textwidth}@{}}
\toprule
Source & Linchpin & Connection\\
\midrule
\endhead
Kepler conjecture & Integer points in a box, \S\ref{sec:kepler}
 & Equivalent to the HOL Light statement\\
Sato--Tate & Cubic congruences and Catalan moments, \S\ref{sec:st}
 & Equivalent for the specified curves\\
Riemann hypothesis & Three arithmetic criteria, \S\ref{sec:rh}
 & Each equivalent; open\\
Fundamental lemma & Twelve-square counts at primes, \S\ref{sec:fl}
 & Downstream from the unitary case\\
Finite simple groups & Six assignable entries; prime-power rearrangements,
 \S\ref{sec:cfsg} & Two classification consequences\\
Complex simple Lie algebras & A commutator-closed space of skew matrices,
 \S\ref{sec:lie} & Downstream through Borel's theorem\\
Almgren regularity & A sharp polyhedral filling inequality,
 \S\ref{sec:almgren} & Downstream; provisional as an audit\\
Poincar\'e conjecture & A polynomial with two critical points,
 \S\ref{sec:poincare} & Equivalent in dimension three\\
Weil conjectures & Hypersurface counts; Ramanujan's \(\tau\),
 \S\ref{sec:weil} & Equivalent to the RH part; downstream\\
Birch--Swinnerton-Dyer & Point-count products; rational triangles,
 \S\ref{sec:bsd} & Stronger than rank BSD; conditional consequence\\
\(\mathsf P\ne\mathsf{NP}\) & Polynomial local updates on a line,
 \S\ref{sec:pnp} & Equivalent; open\\
Boolean Pythagorean triples; \(S(5)=160\)
 & Finite coloring statements, \S\ref{sec:coloring}
 & Original statements, already elementary\\
\bottomrule
\end{longtable}
}

\subsection*{Conventions}
We write \(\N=\{0,1,2,\ldots\}\), \([n]=\{1,\ldots,n\}\), and \(\#S\)
for the cardinality of a finite set. On \(\N\), put
\[
 a\mathbin{\dotminus}b=\max(a-b,0),\qquad
 \adiff(a,b)=(a\mathbin{\dotminus}b)+(b\mathbin{\dotminus}a).
\]
Thus \(\adiff(a,b)=|a-b|\), without leaving the natural numbers.
Ranks of rational or integer matrices are taken over \(\Q\), unless
another field is indicated. Limits over primes use all primes outside
the finite exceptional set that is specified.

Finite lists, integer matrices, and rational numbers can be encoded by
natural numbers. We usually leave these encodings implicit. Positive
denominators may be cleared in a finite rational inequality. Neither
convention removes an unbounded quantifier or supplies a rate of
convergence.

\section{The Kepler conjecture}\label{sec:kepler}

For \(x,y\in\N^3\), define
\[
 d(x,y)=\sum_{i=1}^3\adiff(x_i,y_i)^2.
\]
Here \(d\) is the squared Euclidean distance.

\begin{linchpin}[Integer packings in a box]\label{lp:kepler}
For all integers \(m\ge1\) and \(n\ge0\), and every set
\(S\subseteq\{0,\ldots,mn\}^3\), if
\[
 x,y\in S,\quad d(x,y)<4m^2\quad\Longrightarrow\quad x=y,
\]
then
\begin{equation}\label{eq:keplerbox}
 32(\#S)^2\le(n+2)^6.
\end{equation}
\end{linchpin}

\status{A theorem, equivalent to the proposition
\texttt{the\_kepler\_conjecture} in the HOL Light formalization
\cite[\S3]{Flyspeck}.}

The normalization is that of spheres of radius one. Dividing coordinates
by \(m\) gives centers separated by at least \(2\), which explains the
factor \(4m^2\). Put
\[
 \rho=\frac1{4\sqrt2},\qquad
 \alpha=\frac{4\pi}{3}\rho=\frac{\pi}{\sqrt{18}}.
\]
The number \(\rho\) is the optimal number of centers per unit volume.
The HOL Light proposition, written in mathematical notation, is
\begin{equation}\label{eq:holkepler}
 \forall V\subseteq\R^3,\quad
 \operatorname{packing}(V)\ \Longrightarrow\
 \exists c\in\R\ \forall r\ge1,\quad
 \#(V\cap B(0,r))\le\alpha r^3+cr^2,
\end{equation}
where distinct points of a packing have distance at least \(2\).
The constant \(c\) is allowed to depend on \(V\).

\begin{proposition}
Statements \eqref{eq:keplerbox} and \eqref{eq:holkepler} are equivalent.
\end{proposition}
\begin{proof}
Assume \eqref{eq:holkepler}, and set \(P=S/m\).
The periodic set
\[
 W=P+(n+2)\Z^3
\]
is a packing. Points in different copies are separated by at least \(2\)
in some coordinate. A fundamental cube has volume \((n+2)^3\) and
contains \(\#S\) centers. Counting fundamental cubes that meet the
boundary of a large ball gives
\[
 \lim_{r\to\infty}\frac{\#(W\cap B(0,r))}{(4\pi/3)r^3}
 =\frac{\#S}{(n+2)^3}.
\]
Apply \eqref{eq:holkepler} and let \(r\) tend to infinity.
This gives \(\#S\le\rho(n+2)^3\), and hence \eqref{eq:keplerbox}.

For the reverse implication, first consider a packing with cubic period
\(T>0\) and \(q\) centers in a half-open fundamental cube. A block of
\(k^3\) cubes contains \(qk^3\) centers. Choose an integer \(n_k\) with
\(kT<n_k\le kT+1\). Dilate this finite configuration slightly, translate
it into the interior of \([0,n_k]^3\), and approximate the coordinates
by rational numbers. The dilation gives strict separation greater than
\(2\), so a sufficiently close approximation preserves separation and
cardinality. Clearing a common denominator and applying
\eqref{eq:keplerbox} gives
\[
 qk^3\le\rho(n_k+2)^3\le\rho(kT+3)^3.
\]
After division by \(k^3\) and passage to the limit,
\begin{equation}\label{eq:periodic}
 q/T^3\le\rho.
\end{equation}

It remains to recover the quadratic boundary error in
\eqref{eq:holkepler}. Let \(F\subset B(0,r)\) be a finite packing, with
\(N=\#F\). The face-centered cubic lattice
\[
 \Lambda=\sqrt2\{z\in\Z^3:z_1+z_2+z_3\text{ is even}\}
\]
has minimum distance \(2\), covolume \(4\sqrt2\), and cubic periods
\(T=2\sqrt2\,k\). Choose such a period with \(T>2(r+2)\).
For each translate \(\Lambda+t\), delete its points in
\(B(Tz,r+2)\), for every \(z\in\Z^3\), and insert \(F+Tz\).
The result is a periodic packing. If
\[
 M(t)=\#((\Lambda+t)\cap B(0,r+2)),
\]
its number of centers per period is
\(\rho T^3-M(t)+N\). By \eqref{eq:periodic}, \(N\le M(t)\).

Averaging \(t\) over a fundamental cube gives
\[
 N\le\rho\,\vol B(0,r+2)=\alpha(r+2)^3.
\]
Indeed, the average number of points of a translated lattice in a
bounded measurable set is its volume divided by the lattice covolume;
this follows by integrating the sum of the indicator functions of
its lattice translates. A packing has finitely many centers in any
bounded ball, so the estimate applies to \(F=V\cap B(0,r)\).
For \(r\ge1\),
\[
 (r+2)^3\le r^3+26r^2.
\]
This proves \eqref{eq:holkepler}, even with \(c=26\alpha\) independent
of \(V\).
\end{proof}

The shift by \(2\) avoids an unspecified boundary constant.
An equivalent alternative is
\[
 \exists C\in\N\ \forall m,n\ge1\ \forall S,\qquad
 32(\#S)^2\le n^6+Cn^5
\]
under the same packing hypotheses. Statement \ref{lp:kepler} gives
\(C=728\), by expanding \((n+2)^6\). Conversely, this alternative gives
\eqref{eq:periodic} by the same block argument.

The exponent \(5\) cannot be replaced by \(4\). For \(k\ge1\), set
\(n=\lceil\sqrt2\,k\rceil\), and choose
\(\sqrt2<a<n/k\) rational. The centers
\[
 a(i,j,\ell),\qquad 0\le i,j,\ell\le k,\quad i+j+\ell\text{ even},
\]
form a packing in \([0,n]^3\), with
\[
 N\ge\frac{(k+1)^3}{2}>\rho(n+\sqrt2-1)^3.
\]
Thus \(N^2-n^6/32\) is bounded below by a positive constant times
\(n^5\). Clearing denominators gives integer examples.
Both the separation threshold and the boundary exponent matter.

\section{Sato--Tate from cubic congruences}\label{sec:st}

Let \(C_j=\frac1{j+1}\binom{2j}{j}\) be the Catalan numbers. They can also
be defined by \(C_0=1\) and
\(C_{j+1}=\sum_{i=0}^j C_iC_{j-i}\).
For each prime \(p\ne2,31\), put
\[
 A_p=\#\{(x,y)\in\{0,\ldots,p-1\}^2:
              y^2\equiv x^3+x+1\pmod p\},
 \qquad h_p=\min\{h\in\N:h^2\ge p\},
\]
and \(b_p=(p+2h_p)\mathbin{\dotminus} A_p\).
Write \(\mathcal P_X=\{p\le X:p\text{ prime},\ p\ne2,31\}\).

\begin{linchpin}[Catalan moments of cubic counts]\label{lp:st}
For every \(k\in\N\),
\begin{equation}\label{eq:stmom}
 \lim_{X\to\infty}\frac1{\#\mathcal P_X}
       \sum_{p\in\mathcal P_X}\left(\frac{b_p}{h_p}\right)^k
       =C_{k+1}.
\end{equation}
\end{linchpin}

\status{A theorem, equivalent to Sato--Tate for
\(y^2=x^3+x+1\). The nonintegral-\(j\) theorem of
Harris--Shepherd-Barron--Taylor suffices \cite{HSBT}.}

This statement tests one curve. It does not by itself recover the
theorem for all non-CM elliptic curves; the family version below does.

The curve has discriminant \(-16\cdot31\) and
\(j=6912/31\). It has no complex multiplication, since a rational
complex-multiplication \(j\)-invariant is an integer
\cite{SilvermanAdvanced}.
The affine count \(A_p\) omits one point at infinity. Consequently the
Frobenius trace is \(a_p=p-A_p\).
Hasse's bound \(|a_p|\le2\sqrt p\) \cite{Silverman} shows that the
truncated subtraction loses nothing and that
\[
 z_p:=b_p/h_p=2+a_p/h_p\in[0,4],\qquad
 \left|z_p-\left(2+a_p/\sqrt p\right)\right|\le2/h_p\longrightarrow0.
\]

Sato--Tate says that \(a_p/(2\sqrt p)\) has limiting density
\((2/\pi)\sqrt{1-t^2}\) on \([-1,1]\).
After the change of variable \(z=2+2t\), the density is
\[
 d\nu(z)=\frac1{2\pi}\sqrt{z(4-z)}\,dz,\qquad 0\le z\le4.
\]
A beta integral gives
\begin{equation}\label{eq:catalanmom}
 \int_0^4z^k\,d\nu(z)
 =\frac1{k+2}\binom{2k+2}{k+1}=C_{k+1}.
\end{equation}
Thus Sato--Tate implies \eqref{eq:stmom}. Conversely, convergence of
these moments gives convergence against every polynomial. Polynomial
approximation on \([0,4]\) gives convergence against every continuous
function. The vanishing rounding error then recovers Sato--Tate.
This is the full distribution statement for the curve, including the
signs of its traces.

For an entirely arithmetic version, let \(X\ge3\),
\(D_X=X!\), \(G_X=\#\mathcal P_X\), and
\[
 U_{k,X}=\sum_{p\in\mathcal P_X}
          \bigl(b_p(D_X/h_p)\bigr)^k.
\]
The divisions are exact. Statement \ref{lp:st} is equivalent to
\begin{equation}\label{eq:stnat}
 \begin{gathered}
 \forall k\ge0\ \forall q\ge1\ \exists X_0\ge3\ \forall X\ge X_0,\\
 q\,\adiff(U_{k,X},C_{k+1}G_XD_X^k)\le G_XD_X^k.
 \end{gathered}
\end{equation}
In this form there are no real numbers in the statement.

The same construction applies to
\[
 y^2=x^3+Ax+B,\qquad A,B\in\Z,\qquad D=4A^3+27B^2\ne0,
\]
using primes \(p\nmid2D\). The elementary condition
\(D\nmid6912A^3\) says that \(j=6912A^3/D\) is not an integer.
Quantifying \eqref{eq:stmom} over this family is equivalent to the
nonintegral-\(j\) case of Sato--Tate over \(\Q\).

One can cover every non-CM elliptic curve over \(\Q\) by excluding the
following fixed set:
\[
\begin{split}
 J=\{&0,\ 12^3,\ -15^3,\ 20^3,\ -32^3,\ 2\cdot30^3,\ 66^3,\\
     &-96^3,\ -3\cdot160^3,\ 255^3,\ -960^3,\ -5280^3,\
            -640320^3\}.
\end{split}
\]
These are the rational CM \(j\)-invariants, from the classical
class-number-one classification \cite{Cox}. Replace the nonintegrality
condition by
\[
 6912A^3\ne cD\quad\text{for every }c\in J.
\]
Every elliptic curve over \(\Q\) admits an integral short Weierstrass
equation. Changes of model affect only finitely many excluded primes.
The resulting family of moment assertions is therefore equivalent
to the full non-CM Sato--Tate theorem over \(\Q\)
\cite[Corollary 8.9]{BLGHT}. This last equivalence uses the
classification of rational CM invariants in addition to the elementary
moment argument.

\section{Three formulations of the Riemann hypothesis}\label{sec:rh}

The following three statements retain different features of the Riemann
hypothesis. The first has the shortest notation. The second asks for
finite certificates of approximation. The third consists entirely of
universal rational inequalities.

\subsection{Squarefree counting}
Let \(E(n)\) and \(O(n)\) count the squarefree integers in \([n]\)
with, respectively, an even and an odd number of distinct prime factors.
The integer \(1\) is counted in \(E(n)\). Put
\(D(n)=\adiff(E(n),O(n))\).

\begin{linchpin}[Squarefree cancellation]\label{lp:mobius}
For every integer \(k\ge1\), there is \(N\ge1\) such that
\[
 D(n)^{2k}\le n^{k+1}\qquad(n\ge N).
\]
\end{linchpin}
\status{Open; equivalent to the Riemann hypothesis.}

Let \(M(x)=\sum_{a\le x}\mu(a)\), where \(\mu\) is the M\"obius
function. Then \(D(n)=|M(n)|\). Littlewood's criterion states
\[
 \mathrm{RH}\quad\Longleftrightarrow\quad
 M(x)=O_\eps(x^{1/2+\eps})\quad\text{for every }\eps>0;
\]
see \cite{Littlewood,Soundararajan}. Under RH use
\(\eps=1/(4k)\) and absorb the constant into \(n^{1/2}\) after
raising to the power \(2k\). Conversely, choose \(k\) arbitrarily large.

The direction from cancellation to RH has a short explanation.
Partial summation makes
\[
 s\int_1^\infty M(x)x^{-s-1}\,dx
\]
holomorphic on \(\Re s>1/2\). It agrees with \(1/\zeta(s)\) on
\(\Re s>1\), so the zeta function has no zeros to the right of the
critical line. Its functional equation gives the remaining assertion.
The reverse implication is the substantial analytic part of the
criterion.

\subsection{Approximation by remainders}
Write \(r_d(n)\) for the remainder on dividing \(n\) by \(d\).
For \(m\ge2\) and \(c_2,\ldots,c_m\in\Q\), put
\[
 F_c(n)=\sum_{d=2}^m c_d r_d(n),\qquad
 B_c=1+\sum_{d=2}^m |c_d|(d-1).
\]

\begin{linchpin}[Finite remainder certificates]\label{lp:remainders}
For every integer \(q\ge1\), there are integers \(m\ge2\), \(N\ge1\)
and rational numbers \(c_2,\ldots,c_m\) such that
\begin{equation}\label{eq:remainder}
 q\left(\sum_{n=1}^{N}\frac{(1-F_c(n))^2}{n(n+1)}
             +\frac{B_c^2}{N+1}\right)<1.
\end{equation}
\end{linchpin}
\status{Open; equivalent to RH by the
Nyman--Beurling--B\'aez-Duarte criterion, in its sequence form.}

The sequence criterion says that RH is equivalent to the constant
sequence \(1\) belonging to the closed linear span of the remainder
sequences in the norm
\[
 \|f\|^2=\sum_{n=1}^\infty\frac{|f(n)|^2}{n(n+1)}.
\]
Bagchi gives this precise sequence version \cite[Theorem 1]{Bagchi},
using the fractional parts \(r_d(n)/d\), which have the same linear
span. Its analytic antecedents are
\cite{Nyman,Beurling,BaezDuarte}. Real coefficients suffice by taking
real parts, and rational coefficients suffice by finite-dimensional
approximation.

Since \(|1-F_c(n)|\le B_c\), the omitted tail has the explicit bound
\[
 \sum_{n>N}\frac{(1-F_c(n))^2}{n(n+1)}
 \le B_c^2\sum_{n>N}\left(\frac1n-\frac1{n+1}\right)
 =\frac{B_c^2}{N+1}.
\]
This proves one implication. For the other, first choose an
approximation with squared norm less than \(1/(2q)\), then make
\(B_c^2/(N+1)<1/(2q)\). Every witness to
\eqref{eq:remainder} is checked by a finite rational calculation.

Borisov's work connects this circle of ideas with factorial ratios and
quotient singularities \cite{Borisov}. It provides a relevant geometric
context, but the remainder criterion above is attributed to the
Nyman--Beurling--B\'aez-Duarte theory.

\subsection{A rational form of Lagarias's inequality}
Set
\[
 H_n=\sum_{j=1}^n\frac1j,\qquad
 \sigma(n)=\sum_{d\mid n}d.
\]
For rational \(h\ge1\) and integer \(m>h\), define
\[
 U_m(h)=\left(\frac{m}{m-h}\right)^m,\qquad
 V_m(h)=(h-1)\sum_{j=0}^{m-1}\frac1{m+j(h-1)}.
\]

\begin{linchpin}[Divisor sums and rational upper bounds]\label{lp:lagarias}
For every \(n\ge1\) and every \(m\ge n+1\),
\begin{equation}\label{eq:lagariasrational}
 \sigma(n)\le H_n+U_m(H_n)V_m(H_n).
\end{equation}
\end{linchpin}
\status{Open; equivalent to RH by Lagarias's theorem \cite{Lagarias},
which uses Robin's work \cite{Robin}.}

Lagarias's criterion is
\begin{equation}\label{eq:lagarias}
 \sigma(n)\le H_n+e^{H_n}\log H_n\qquad(n\ge1).
\end{equation}
For fixed \(h\ge1\), the exponential limit gives
\(U_m(h)\ge e^h\) and \(U_m(h)\to e^h\).
The quantity \(V_m(h)\) is the left Riemann sum for
\(\int_1^h dt/t\), so \(V_m(h)\ge\log h\) and
\(V_m(h)\to\log h\). These quantities are nonnegative.
Thus \eqref{eq:lagarias} implies \eqref{eq:lagariasrational};
letting \(m\to\infty\) proves the converse.
All denominators are positive because \(H_n\le n<m\).

Clearing denominators makes Statement \ref{lp:lagarias} a universal
assertion about natural numbers. For example,
\(H_n=A_n/n!\), where \(A_n=\sum_{j=1}^n n!/j\) is an integer.
If RH is false, a finite pair \((n,m)\) violates
\eqref{eq:lagariasrational}, and the violation is verifiable by
exact arithmetic. This is a statement about the form of a possible
counterexample, not a method for finding one.

\section{The fundamental lemma and twelve squares}\label{sec:fl}

Define
\[
 R_{12}(n)=\#\{(x_1,\ldots,x_{12})\in\Z^{12}:
                       x_1^2+\cdots+x_{12}^2=n\}.
\]
Order and signs are counted. For an odd prime \(p\), put
\[
 h_p=\min\{h\in\N:h^2\ge p^5\},\qquad
 b_p=(R_{12}(p)+32h_p)\mathbin{\dotminus}8(p^5+1),
\]
and \(P(X)=\#\{p\le X:p\text{ is an odd prime}\}\).

\begin{linchpin}[Moments of twelve-square counts]\label{lp:12squares}
For every \(k\in\N\),
\[
 \lim_{X\to\infty}\frac1{P(X)}
       \sum_{\substack{3\le p\le X\\p\ {\rm prime}}}
             \left(\frac{b_p}{16h_p}\right)^k=C_{k+1}.
\]
\end{linchpin}

\status{A theorem, equivalent to the twelve-square distribution theorem
of Barnet-Lamb--Geraghty--Harris--Taylor \cite[Corollary 8.6]{BLGHT}.
Their proof is downstream from the fundamental lemma for unitary
groups. No equivalence with the fundamental lemma is asserted.}

The connection was noted in Hales's account of Ng\^o's work
\cite[Theorem 2]{HalesNgo}. For odd primes,
\begin{equation}\label{eq:twelvesquaresmodular}
 R_{12}(p)=8(p^5+1)+16a_p,\qquad
 \sum_{n\ge1}a_nq^n=q\prod_{j\ge1}(1-q^{2j})^{12}.
\end{equation}
The product is a modular form of weight \(6\) and level \(4\).
Its normalized coefficients \(a_p/(2p^{5/2})\) have the semicircle
distribution on \([-1,1]\). Deligne's coefficient bound
\(|a_p|\le2p^{5/2}\) \cite[Theorem 8.2]{Deligne} shows that the
subtraction in \(b_p\) does not truncate. Moreover,
\[
 0\le\frac{b_p}{16h_p}\le4,\qquad
 \frac{b_p}{16h_p}-\left(2+\frac{a_p}{p^{5/2}}\right)\longrightarrow0.
\]
The argument of \S\ref{sec:st}, including \eqref{eq:catalanmom}, proves
the asserted equivalence. Deligne's bound supplies the common compact
interval needed to pass between moments and distributions; it is an
additional established dependency of this bridge.

The dependency on the fundamental lemma can be identified more
precisely than a general appeal to the Langlands program.
The construction of automorphic Galois representations used in
\cite[\S1]{BLGHT} invokes the unitary-group fundamental lemma of
Laumon--Ng\^o \cite{LaumonNgo}, together with transfer results of
Waldspurger \cite{WaldspurgerFL}. These representations enter the potential automorphy
argument that proves the distribution theorem. Thus this example
tests a substantial case of the fundamental lemma, already available
before Ng\^o's general theorem \cite{Ngo}. It should not be described
as requiring the full generality of that later result.

An especially short consequence retains only the sign of the error.
Let
\[
 A(X)=\#\{p\le X:p\text{ odd prime},\
                  R_{12}(p)>8(p^5+1)\}.
\]
Then
\begin{equation}\label{eq:12sign}
 \forall q\ge1\ \exists X_0\ge3\ \forall X\ge X_0,\qquad
 q\,\adiff(2A(X),P(X))\le P(X).
\end{equation}
The positive and negative halves of the semicircle each have measure
\(1/2\). Statement \eqref{eq:12sign} is therefore downstream from
Statement \ref{lp:12squares}, but it loses most of the distribution
theorem.

The integer count itself can be written using only natural numbers:
\[
 R_{12}(n)=
 \sum_{\substack{x_1,\ldots,x_{12}\in\{0,\ldots,n\}\\
                   x_1^2+\cdots+x_{12}^2=n}}
       2^{\,\#\{i:x_i>0\}}.
\]
Replacing a limit by its quantified definition and clearing the finite
denominators gives an arithmetic statement, as in
\eqref{eq:stnat}. No modular forms or Galois representations occur
in the resulting statement.

\section{Consequences of the classification of finite simple groups}
\label{sec:cfsg}

A list \(a=(a_0,\ldots,a_{n-1})\) will be called a \emph{rearrangement}
if its entries are precisely \(0,\ldots,n-1\), each occurring once.
For two rearrangements define
\[
 a*b=(a_{b_0},\ldots,a_{b_{n-1}}).
\]
A nonempty set of rearrangements closed under this operation is a
permutation group: powers of any element give the identity and its
inverse. The following statements avoid group-theoretic terminology
in their hypotheses and conclusions.

\begin{linchpin}[Six freely assignable entries]\label{lp:six}
Let \(n\ge6\), and let \(S\) be a set of rearrangements of
\(0,\ldots,n-1\). Suppose that \(a*b\in S\) whenever \(a,b\in S\).
Suppose also that, for every six pairwise distinct numbers
\(y_0,\ldots,y_5<n\), some \(a\in S\) satisfies \(a_i=y_i\)
for \(0\le i\le5\). Then
\[
 2\#S\ge n!.
\]
\end{linchpin}
\status{A theorem downstream from the classification of finite simple
groups (CFSG). It is equivalent to the classification consequence
that every finite \(6\)-transitive permutation group is alternating
or symmetric.}

The six-entry condition means that the orbit of the ordered tuple
\((0,1,\ldots,5)\) contains every ordered tuple of distinct entries.
For a group this is exactly \(6\)-transitivity. The classification
of multiply transitive permutation groups gives \(S=A_n\) or \(S_n\);
see \cite{Cameron,ABC}. Conversely, the displayed bound gives
\([S_n:S]\le2\). The only subgroup of index two in \(S_n\) is \(A_n\).
Thus the translation loses no content of this consequence of CFSG.

The factor \(2\) is attained by \(A_n\) for \(n\ge8\).
The number six cannot be replaced by five: the Mathieu group
\(M_{12}\), of order \(95040\), is sharply \(5\)-transitive and has
order less than \(12!/2\). These facts are part of the standard
permutation-group description \cite{Cameron}.

For a rearrangement \(a\), define
\(a^{[0]}(i)=i\) and \(a^{[r+1]}(i)=a_{a^{[r]}(i)}\).

\begin{linchpin}[A prime-power rearrangement]\label{lp:derangement}
Let \(n>1\), and let \(S\) be a composition-closed set of
rearrangements such that, for every \(y<n\), some \(a\in S\) has
\(a_0=y\). Then there are \(a\in S\), a prime \(p\), and an integer
\(k\ge1\), with \(p^k\le n\), such that
\[
 a_i\ne i\quad\hbox{and}\quad a^{[p^k]}(i)=i
 \qquad(0\le i<n).
\]
\end{linchpin}
\status{A theorem downstream from CFSG, equivalent to the
Fein--Kantor--Schacher theorem \cite{FKS}.}

The latter theorem states that a finite transitive permutation group
of degree greater than one has a fixed-point-free element of
prime-power order. For a permutation of prime-power order, the order
equals the length of its longest cycle, and is at most \(n\).
Conversely, the displayed conditions imply that the order of \(a\)
is a nontrivial power of \(p\). The original proof of
Fein--Kantor--Schacher explicitly invokes the classification.
Neither of these two linchpins is asserted to imply CFSG.

\section{Cartan's classification and a row of a matrix}\label{sec:lie}

The source here is the Killing--Cartan classification of finite-dimensional
nonabelian simple Lie algebras over \(\C\), up to isomorphism: the four
classical families and five exceptional types. The form used most
directly by Borel is the corresponding classification of compact real
simple Lie algebras. Complexification and passage to the compact real
form give inverse correspondences between these isomorphism classes;
the compact real form exists and is unique up to isomorphism
\cite{Humphreys,Knapp}. The classification of all real forms is not
needed here.

The following statement starts with an arbitrary commutator-closed
space of matrices. Thus the structural theory of Lie algebras enters
before any classification of root systems can be applied.

\begin{linchpin}[One unrestricted row]\label{lp:lierow}
Let \(n\ge9\) be odd. Let \(V\) be a \(\Q\)-linear subspace of the
skew-symmetric \(n\times n\) rational matrices. Suppose that
\[
 A,B\in V\quad\Longrightarrow\quad AB-BA\in V
\]
and that every vector of \(\Q^{n-1}\) occurs as the last \(n-1\)
entries of the first row of a matrix in \(V\). Then
\[
 V=\{A\in M_n(\Q):A^{\mathsf T}=-A\}.
\]
\end{linchpin}

\status{A theorem downstream from the classification of complex simple
Lie algebras, through their compact real forms and
Borel's classification of compact connected groups transitive on
even-dimensional spheres \cite{Borel}. No converse to Cartan's
classification is claimed.}

Borel's theorem says that the Lie algebra of an effective compact
connected group transitive on \(S^{2r}\) is \(\so(2r+1)\), except
that \(\mathfrak g_2\) is also possible on \(S^6\).
There are two steps in his argument. Theorem II shows that the group
is simple, using the simple connectivity of the sphere and its Euler
characteristic \(2\). Theorem III then classifies the possible simple
groups, explicitly using the Killing--Cartan classification
\cite[pp.~583--586, Theorems II and III]{Borel}.

Here is the reduction. Extend scalars to
\(\mathfrak h=\operatorname{span}_{\R}V\subseteq\so(n)\), and let
\(G\) be the closure in \(\SO(n)\) of the subgroup generated by
\(\exp(\mathfrak h)\). It is compact and connected. At \(e_1\),
the possible tangent vectors include
\[
 \{Xe_1:X\in\mathfrak h\}=e_1^\perp.
\]
Hence the orbit of \(e_1\) is open in \(S^{n-1}\). It is closed by
compactness, so it is the whole sphere. Borel's theorem gives
\(G=\SO(n)\). Here \(n-1\) is even. The bound \(n\ge9\) is
chosen for convenience to exclude the exceptional \(G_2\) action
on \(S^6\).

One must still account for the passage to the closure. The space
\(\mathfrak h\) is invariant under conjugation by each \(\exp(X)\)
with \(X\in\mathfrak h\). It is therefore invariant under \(G\).
Consequently it is a nonzero ideal of \(\so(n)\). This algebra is
simple for \(n\ge5\), so \(\mathfrak h=\so(n)\). Equality of dimensions
gives the result over \(\Q\).

There is a finite integer version. Given skew-symmetric integer
matrices \(A_1,\ldots,A_s\), let \(u(A)\) list the entries above the
diagonal, and set
\[
 C=[u(A_1)\ \cdots\ u(A_s)].
\]
Let \(R\) be the submatrix in the rows indexed by
\((1,2),\ldots,(1,n)\). For odd \(n\ge9\), the assertion is
\begin{equation}\label{eq:lierank}
 \left.
 \begin{aligned}
 \rank R&=n-1,\\
 \rank[C\ u(A_iA_j-A_jA_i)]&=\rank C\quad(1\le i,j\le s)
 \end{aligned}
 \right\}
 \ \Longrightarrow\
 \rank C=\frac{n(n-1)}2.
\end{equation}
Every condition is a condition on integer minors. Conversely, a
rational subspace has a basis that becomes integral on clearing
denominators, so this version is equivalent to
Statement \ref{lp:lierow}.

The dimension restrictions are genuine. When \(n=2m\), matrices
\[
 \begin{pmatrix}P&-Q\\Q&P\end{pmatrix},
 \qquad P^{\mathsf T}=-P,\quad Q^{\mathsf T}=Q,
\]
give a proper commutator-closed rational space with an unrestricted
first row, for \(m\ge2\). Its dimension is \(m^2\).
In dimension seven, the compact algebra \(\mathfrak g_2\) in its
octonionic representation gives the exceptional transitive action.
These are structural obstructions to the conclusion, rather than
features of a chosen root diagram.

\section{Almgren regularity and polyhedral fillings}\label{sec:almgren}

Almgren's regularity theorem bounds the Hausdorff dimension of the
interior singular set of an \(m\)-dimensional area-minimizing integral
current by \(m-2\) \cite{Almgren}. A current may be regarded, for the
present purpose, as a generalized oriented surface with integer
multiplicity, for which volume and boundary remain defined under
limits. The linchpin below avoids this language in its statement.

Fix an ambient dimension \(N\ge3\). A rational polyhedral \(k\)-chain
in \(\R^N\) is a finite integer
linear combination of oriented affine \(k\)-simplices with rational
vertices, taken modulo subdivision and cancellation. Its boundary
is the alternating sum of its faces, extended linearly.
For \(x=(x_1,\ldots,x_N)\), set
\[
 G(x)=\operatorname{diag}(1,1+x_1^2,\ldots,1+x_1^2).
\]
If \(\sigma=[v_0,\ldots,v_k]\), write
\(B=(v_1-v_0,\ldots,v_k-v_0)\) and
\(\Delta_k=\{u\in\R^k:u_i\ge0,\ \sum u_i\le1\}\).
Define
\begin{equation}\label{eq:weightedvolume}
 W_k(\sigma)=\int_{\Delta_k}
       \sqrt{\det(B^{\mathsf T}G(v_0+Bu)B)}\,du.
\end{equation}
For a chain, subdivide to account for overlaps, cancel opposite
multiplicities, and sum with absolute multiplicities.

\begin{linchpin}[A sharp weighted filling inequality]\label{lp:almgren}
For every \(N\ge3\), every rational polyhedral \(2\)-chain \(P\)
in \(\R^N\) with
\(\partial P=0\), and every integer \(r\ge1\), there is a rational
polyhedral \(3\)-chain \(Q\) in \(\R^N\) such that
\[
 \partial Q=P,\qquad
 36\pi W_3(Q)^2<W_2(P)^3+\frac1r.
\]
\end{linchpin}

\status{A theorem downstream from Almgren regularity through Schulze's
sharp isoperimetric inequality \cite{Schulze}. As a linchpin for
Almgren's theorem it is provisional: the proof dependency is
documented, but the possibility of a bypass is substantial.}

Formula \eqref{eq:weightedvolume} is the simplex volume for the metric
\[
 g=dt^2+(1+t^2)(dy_1^2+\cdots+dy_{N-1}^2)
 \quad\hbox{on }\R^N.
\]
The metric dominates the Euclidean metric and is complete.
Its underlying space is simply connected. With
\(f(t)=\sqrt{1+t^2}\), the mixed and horizontal sectional curvatures
are, respectively,
\[
 -f''/f=-\frac1{(1+t^2)^2},\qquad
 -(f'/f)^2=-\frac{t^2}{(1+t^2)^2}.
\]
The warped-product curvature formula therefore gives nonpositive
sectional curvature \cite{ONeill}.

Schulze's theorem applies in every ambient dimension \(N\ge3\),
in a complete simply connected manifold of nonpositive sectional
curvature. A compact integral \(2\)-cycle \(P\) in our space has a
compact least-mass integral \(3\)-dimensional filling \(T\).
Indeed, coning gives a compact competitor. Nearest-point projection
onto a closed geodesic ball containing \(P\) fixes \(P\) and does not
increase mass \cite[Proposition II.2.4]{BridsonHaefliger}.
The ball is compact by completeness, so integral-current compactness
and lower semicontinuity give a minimizer
\cite[\S\S4.2.16--4.2.17]{Federer}. Schulze's inequality is
\[
 36\pi\,\mathbf M_g(T)^2\le\mathbf M_g(P)^3
 \qquad\text{\cite[Theorem 1.2]{Schulze}}.
\]
The indices \(2\) and \(3\) are the dimensions of the boundary and
the filling. The constant \(36\pi\) comes from the area and volume
of an ordinary Euclidean three-ball:
\(36\pi(4\pi/3)^2=(4\pi)^3\). It is independent of \(N\).
In particular, ambient dimension six has no special role in the
inequality. Changing the dimensions of the boundary and filling would
be a different generalization, with different exponents and constant.
Schulze's sharp theorem does not give that generalization; his
Remark~1.5 discusses non-sharp estimates in other dimensions.

The passage to rational chains requires an approximation relative to
the prescribed boundary. We give the details, including the change
from Euclidean to Riemannian mass.

\begin{lemma}[Relative rational approximation]\label{lem:rationalfilling}
Let \(g\) be a smooth Riemannian metric on \(\R^N\), and let \(T\)
be a compactly supported integral \(k\)-current, \(1\le k\le N\).
Suppose that \(\partial T=P\) is a rational polyhedral chain.
For every \(\eps>0\), there is a rational polyhedral chain \(Q\)
with integer coefficients such that
\[
 \partial Q=P,\qquad \mathbf M_g(Q)<\mathbf M_g(T)+\eps.
\]
\end{lemma}

\begin{proof}
Write \(\mathbf M\) for Euclidean mass. We first obtain polyhedral
chains with real vertices, integer coefficients, the exact boundary
\(P\), and convergent Euclidean mass.
Integral polyhedral approximation
\cite[\S\S4.2.21--4.2.22]{Federer} gives chains \(B_j\) with
\(\mathbf M(B_j)\to\mathbf M(T)\) and decompositions
\[
 T-B_j=U_j+\partial V_j,\qquad
 \mathbf M(U_j)+\mathbf M(V_j)\longrightarrow0,
\]
where \(U_j,V_j\) are integral currents and all supports lie in a
fixed compact set. This is approximation in the integral flat norm,
so the correction currents also have integer multiplicities.
Since \(\partial U_j=P-\partial B_j\) is polyhedral, the integral
deformation theorem \cite[\S4.2.9]{Federer}, with mesh \(\delta_j\),
gives
\[
 U_j=R_j+E_j+\partial Z_j,
\]
where \(R_j,E_j\) are integral polyhedral chains and
\[
 \begin{aligned}
 \mathbf M(R_j)&\le C\bigl(\mathbf M(U_j)
                       +\delta_j\mathbf M(\partial U_j)\bigr),\\
 \mathbf M(E_j)&\le C\delta_j\mathbf M(\partial U_j),\qquad
 \mathbf M(Z_j)\le C\delta_j\mathbf M(U_j).
 \end{aligned}
\]
Here \(C\) depends only on the dimensions. The fact that the boundary
is polyhedral makes the boundary error \(E_j\) polyhedral as well;
see also the two-step argument in \cite[\S1.2]{CFM}.
Choose \(\delta_j\to0\) with
\(\delta_j\mathbf M(\partial U_j)\to0\), and set
\(A_j=B_j+R_j+E_j\). Then
\[
 \partial A_j=P,\qquad T-A_j=\partial(V_j+Z_j).
\]
Thus \(A_j\to T\) in flat norm and
\(\limsup\mathbf M(A_j)\le\mathbf M(T)\); lower semicontinuity gives
\(\mathbf M(A_j)\to\mathbf M(T)\). The deformation moves supports
by at most a constant times \(\delta_j\), so a common compact set
still contains them.

Regard these currents as measures with values in the Euclidean space
\(\Lambda^k\R^N\). Flat convergence and the uniform mass bound give
weak convergence of these vector measures. Because the currents are
rectifiable, their polar vectors are simple, and their Euclidean
total variations are exactly their masses. The convergence just
proved therefore satisfies the hypotheses of Reshetnyak's
continuity theorem \cite{Reshetnyak}; see \cite[Theorem 2.39]{AFP}.
Apply it to the continuous function
\(\Phi_g(x,\xi)=|\xi|_{g_x}\), the norm on exterior powers induced
by the metric, restricted to Euclidean unit vectors \(\xi\).
On a common compact neighborhood this function is bounded. We obtain
\[
 \mathbf M_g(A_j)\longrightarrow\mathbf M_g(T).
\]
Fix \(A=A_j\) with
\(\mathbf M_g(A)<\mathbf M_g(T)+\eps/2\).

It remains to make the vertices rational without changing the
boundary chain. Represent \(P\) on a finite rational simplicial
complex \(L\), and choose a common finite triangulation \(K\) of
\(A\) and \(L\). The subdivision may introduce irrational vertices
on \(L\), so simply fixing all boundary vertices would not suffice.
For each vertex of \(K\) on \(|L|\), choose a nearby rational point
in the smallest face of \(L\) containing it. Such points are dense
in that face. Choose nearby rational points for the remaining
vertices, and extend these choices affinely over each simplex of
\(K\), obtaining a piecewise affine map \(f\).

For every subdivided simplex of \(P\), both \(f\) and the straight
homotopy \(H(s,x)=(1-s)x+sf(x)\) remain in the same face of \(L\),
of dimension at most \(k-1\). Hence the swept-out \(k\)-current
\(H_\#([0,1]\times P)\) is zero. Since \(\partial P=0\), the
homotopy formula gives
\[
 f_\#P-P=\partial H_\#([0,1]\times P)=0.
\]
Consequently \(Q=f_\#A\) is rational polyhedral with integer
coefficients and \(\partial Q=f_\#P=P\).
Write \(A=\sum_\sigma a_\sigma\sigma\) on \(K\), after cancellation.
The \(g\)-volume of each of these finitely many simplices is continuous
in its vertices. Thus the choices can be made so close that
\[
 \mathbf M_g(Q)\le
 \sum_\sigma |a_\sigma|\,\mathbf M_g(f_\#\sigma)
 <\mathbf M_g(A)+\eps/2.
\]
Possible overlaps in the images only decrease mass after cancellation.
This proves the lemma.
\end{proof}

Apply the lemma to the minimizing filling \(T\), choosing \(\eps>0\)
so small that
\[
 36\pi\bigl((\mathbf M_g(T)+\eps)^2-\mathbf M_g(T)^2\bigr)<1/r.
\]
For polyhedral chains the metric mass is exactly the weighted volume
in \eqref{eq:weightedvolume}. Schulze's inequality and
\(\partial Q=P\) now give Statement \ref{lp:almgren}.

Schulze invokes Almgren's singular-set bound for minimizing
\emph{three}-currents in the uniqueness argument of
\cite[\S5, Lemma 5.2]{Schulze}. Here Almgren gives Hausdorff
dimension at most \(3-2=1\) for the interior singular set.
This codimension two is measured within the three-dimensional
current; the ambient codimension of the filling is \(N-3\).
Varying \(N\) thus includes three-dimensional fillings in arbitrary
codimension, but does not test Almgren's theorem in every intrinsic
dimension.
Small regular patches
are removed from a minimizing filling. The codimension-two
singular-set estimate and unique continuation are used to obtain
uniqueness for the remaining problem, which enters the proof of
the isoperimetric inequality. This is a specific use of the
regularity theorem, rather than an appeal to an unspecified result
of Almgren.

There are reasons for caution about the choice of linchpin.
The metric has translations and rotations in the \(y\)-variables,
and projection onto \(t=0\) contracts lengths. When \(N\ge4\), its
sharp constant is already witnessed by Euclidean round three-balls
in that slice.
These facts leave room for a special proof that avoids the
regularity theorem. Moreover, another uniqueness argument might
replace its use in Schulze's proof.

Projection alone does not prove the result: it changes the prescribed
boundary. For example, when \(N\ge4\), the cylinder needed to restore
a small two-sphere at height
\(t_0\ne0\) has volume of order its radius squared, whereas the desired
filling estimate has order its radius cubed. Thus the most immediate
shortcut fails. Nevertheless, no converse has been established,
and no claim of indispensability is justified. This example records
a valid consequence and an unresolved question about its value
as an audit.

The same argument gives a broader version: allow any symmetric
rational-polynomial \(N\times N\) matrix
field \(G\) with \(G(x)\succeq I\) and nonpositive sectional
curvature, and use \eqref{eq:weightedvolume} with this \(G\).
The lower bound on the metric ensures completeness. This removes
the symmetry of the particular example, but it still gives no
reverse implication to Almgren regularity and no assertion that
this polynomial class represents every relevant geometry.

If desired, the integrals can be removed from the formal statement.
Their integrands are square roots of nonnegative rational
polynomials on rational simplices. Subdivision and explicit
continuity estimates give rational upper and lower bounds to
arbitrary accuracy; the same is true of \(\pi\).
A strict inequality therefore has a finite rational certificate.
The resulting assertion has the form
\(\forall P,r\ \exists Q,s\), where \(s\) certifies the numerical
inequality and all checks are finite.

\section{Poincar\'e in dimension three}\label{sec:poincare}

Here the polynomial models cover every closed smooth three-manifold.
This representation theorem prevents the loss of generality that
is a concern in the preceding example.

\begin{linchpin}[Two critical points on a polynomial three-manifold]
\label{lp:poincare}
Let \(p_1,\ldots,p_s\in\Z[x_1,\ldots,x_7]\), and set
\[
 X=\{x\in\R^7:p_1(x)=\cdots=p_s(x)=0\}.
\]
Suppose that:
\begin{enumerate}
\item \(X\) is nonempty, bounded, and connected;
\item at each point of \(X\), four of the \(p_i\) have independent
gradients, and their common zero set agrees locally with \(X\);
\item every continuous map \(S^1\to X\) extends to a continuous
map of the closed disk into \(X\).
\end{enumerate}
Then there is \(h\in\Z[x_1,\ldots,x_7]\) such that \(h|_X\) has
exactly two critical points, both nondegenerate.
\end{linchpin}

\status{A theorem equivalent to the three-dimensional Poincar\'e
conjecture, using smooth structures in dimension three,
the rational Nash--Tognoli theorem, and elementary Morse theory.
Perelman's work proves the source theorem
\cite{Perelman1,Perelman2,Perelman3}; see also \cite{MorganTian}.}

The first two assumptions say that \(X\) is a compact connected
smooth three-manifold without boundary. The third says it is
simply connected. A critical point is taken along \(X\); the
ambient gradient of \(h\) need not vanish.

Assume Poincar\'e. Uniqueness of smooth structures in dimension
three \cite{Moise} gives a diffeomorphism \(X\to S^3\).
Pull back the ordinary height function on \(S^3\). It has two
nondegenerate critical points. Extend this smooth function to
an ambient neighborhood and approximate it in the \(C^2\) norm
on a compact neighborhood by a polynomial. Such approximation
follows, for example, by polynomial approximation with derivatives
on a box after taking a smooth extension. Rational coefficients
can be used by a further sufficiently small perturbation.

A sufficiently small \(C^2\) perturbation preserves the two Morse
critical points and creates no others. Near each critical point,
nondegeneracy gives stability; on the complement of small
neighborhoods the tangential gradient has a positive lower bound.
Multiplying the rational polynomial by a positive common
denominator gives the required integer polynomial.

Conversely, a compact connected manifold with a Morse function
having exactly two critical points is homeomorphic to a sphere
\cite[Theorem 4.1]{Milnor}. In dimension three, neighborhoods of
the minimum and maximum are balls, and the region between them is
\(S^2\times[0,1]\). Gluing the two balls along their boundary gives
\(S^3\), since a homeomorphism of \(S^2\) extends over the ball.

To apply this to an arbitrary closed smooth three-manifold, use
the rational Nash--Tognoli theorem of Ghiloni--Savi
\cite[Theorem 1.7]{GhiloniSavi}. Every compact smooth
\(d\)-manifold has a nonsingular algebraic model in
\(\R^{2d+1}\), with both its global equations and its local
nonsingularity defined over \(\Q\). For \(d=3\) this is
\(\R^7\). A finite generating family for the rational vanishing
ideal provides the required equations; locally, four of its
gradients are independent. Clear denominators.
The linchpin now proves Poincar\'e for smooth three-manifolds,
and existence of smooth structures in dimension three
\cite{Moise} gives the topological statement.

The conclusion also has a direct algebraic description.
Let \(J(x)\) have rows \(\nabla p_i(x)^{\mathsf T}\).
On \(X\), \(\rank J(x)=4\) and \(T_xX=\ker J(x)\).
A point is critical precisely when
\[
 \rank\begin{pmatrix}J(x)\\ \nabla h(x)^{\mathsf T}\end{pmatrix}=4.
\]
Choose four local defining equations \(q_1,\ldots,q_4\) with
independent gradients, and at a critical point write
\(\nabla h=\sum_i\lambda_i\nabla q_i\).
Nondegeneracy means that the quadratic form
\[
 D^2h-\sum_{i=1}^4\lambda_iD^2q_i
\]
is nonsingular on \(\ker J(x)\).
Thus the assertion about a proposed \(h\) is expressible by real
polynomial equations and inequalities. The hypothesis about loops
is retained in its usual topological form. There is no imposed
bound on the degree of \(h\).

\section{The Weil conjectures}\label{sec:weil}

We distinguish two linchpins. The first retains the Riemann-hypothesis
part of the Weil conjectures, using a substantial reduction theorem.
The second is the familiar Ramanujan inequality, whose statement is
particularly short.

\subsection{Counting zeros of a homogeneous polynomial}
Let \(K\) be a finite field with \(q\) elements, and let
\(F\in K[x_1,\ldots,x_m]\) be nonzero and homogeneous of degree
\(d\ge1\), where \(m\ge3\). Impose the following smoothness condition:
in every finite extension \(K'/K\),
\begin{equation}\label{eq:smoothhyp}
 F(x)=\frac{\partial F}{\partial x_1}(x)=\cdots
      =\frac{\partial F}{\partial x_m}(x)=0
 \quad\Longrightarrow\quad x=0.
\end{equation}
Including \(F(x)=0\) is necessary when the characteristic divides
\(d\). This condition says exactly that the projective hypersurface
is smooth. Put \(A(F,K)=\#\{x\in K^m:F(x)=0\}\).

\begin{linchpin}[A hypersurface counting inequality]\label{lp:weil}
For every \(K,m,d,F\) as above satisfying \eqref{eq:smoothhyp},
\begin{equation}\label{eq:weilcount}
 \bigl(A(F,K)-q^{m-1}\bigr)^2
       \le(d-1)^{2m-2}q^m.
\end{equation}
\end{linchpin}
\status{A theorem. It is equivalent to the Riemann-hypothesis part
of the Weil conjectures for all smooth proper varieties over finite
fields, using the cohomological background and Scholl's reduction
\cite{Scholl}. It is not presented as a reformulation of every
part of the Weil conjectures at once.}

Here is the connection. Let \(X\subset\PP^{m-1}_K\) be the
hypersurface \(F=0\), of dimension \(n=m-2\). Then
\[
 A(F,K)=1+(q-1)\#X(K),\qquad
 q^{m-1}=1+(q-1)(1+q+\cdots+q^n).
\]
The trace formula and weak Lefschetz theorem express the difference
\(\#X(K)-(1+\cdots+q^n)\) as the signed trace on the primitive
middle cohomology. Its dimension is
\[
 B_{m,d}=\frac{(d-1)^m+(-1)^m(d-1)}d
          \le(d-1)^{m-1};
\]
see \cite[\S4]{GhorpadeLachaud}. Deligne's theorem \cite{Deligne}
bounds each eigenvalue in this cohomology by \(q^{n/2}\) in absolute
value. It follows that
\[
 |A(F,K)-q^{m-1}|
 \le(q-1)B_{m,d}q^{(m-2)/2}
 \le(d-1)^{m-1}q^{m/2},
\]
which proves \eqref{eq:weilcount}.

For the converse, fix \(F\) and apply \eqref{eq:weilcount} over every
extension of degree \(r\). Dividing by \(q^r-1\) gives
\[
 \left|\#X(\F_{q^r})-\sum_{j=0}^n q^{rj}\right|
 \le 2(d-1)^{m-1}q^{rn/2}.
\]
If \(\alpha_1,\ldots,\alpha_B\) are the primitive middle eigenvalues,
the trace formula identifies the left side with
\(\left|\sum_i\alpha_i^r\right|\).

We use the elementary power-sum observation that
\[
 \left|\sum_{i=1}^B\alpha_i^r\right|=O(R^r)\ (r\ge1)
 \quad\Longrightarrow\quad |\alpha_i|\le R\ \text{for every }i.
\]
Indeed, the generating function of these sums is
\(\sum_i\alpha_i z/(1-\alpha_i z)\).
A nonzero eigenvalue of modulus greater than \(R\) would give a
pole inside its disk of convergence. Equal eigenvalues add their
positive multiplicities, so their poles cannot cancel.
Apply this observation to every complex realization of the
eigenvalues. Poincar\'e duality pairs \(\alpha\) with \(q^n/\alpha\),
giving \(|\alpha|=q^{n/2}\). The remaining cohomology of a smooth
hypersurface is the known ambient cohomology. Thus the counting
inequality recovers the Riemann hypothesis for smooth hypersurfaces.

Scholl's theorem states that the Riemann hypothesis in dimension
\(d-1\), together with that for smooth hypersurfaces of dimension
\(d\), implies it for all smooth proper varieties of dimension
\(d\) \cite[Theorem 3.3]{Scholl}. Induction, starting in dimension
zero, completes the converse. Scholl's reduction uses de Jong's
alterations \cite{deJong,deJongFamilies}, the Rapoport--Zink
vanishing-cycles spectral sequence \cite{RapoportZink}, and Deligne's
local monodromy theorem for punctually pure sheaves on curves
\cite[Theorem 1.8.4]{DeligneII}; the last is recalled as
Theorem~1.9 of \cite{Scholl}. These are established dependencies of
the reduction, not further conjectures. In particular, the local
monodromy theorem used here has a proof independent of the general
Riemann hypothesis being recovered \cite[Introduction]{Scholl}.
The reduction is substantial,
and its explicit inclusion is essential to the claimed strength of
the linchpin.

Finite fields can be described by finite addition and multiplication
tables. Thus both the hypothesis over extensions and the conclusion
can be stated using finite algebraic data, although the hypothesis
quantifies over all finite extensions. The coarse constant in
\eqref{eq:weilcount} was chosen to simplify the statement.
A sharp Betti-number constant is unnecessary for the reverse
implication.

\subsection{Ramanujan's coefficients}
Define integers \(\tau(n)\) by the formal power series
\[
 t\prod_{j=1}^\infty(1-t^j)^{24}
       =\sum_{n=1}^\infty\tau(n)t^n.
\]
Each coefficient requires only finitely many factors.

\begin{linchpin}[Ramanujan's inequality]\label{lp:tau}
For every prime \(p\),
\[
 \tau(p)^2\le4p^{11}.
\]
\end{linchpin}
\status{A theorem downstream from Deligne's Riemann hypothesis over
finite fields \cite[Theorem 8.2]{Deligne}. No converse is claimed.}

The roots of \(T^2-\tau(p)T+p^{11}\) are realized in the
appropriate degree of the cohomology of a Kuga--Sato variety.
Deligne's theorem gives absolute value \(p^{11/2}\) for each root,
and their sum is \(\tau(p)\). The square in the displayed inequality
removes the only real power from the usual statement.
This is an example where a classical formulation already provides
nearly all the desired simplification.

\section{Birch and Swinnerton-Dyer}\label{sec:bsd}

The original experiments of Birch and Swinnerton-Dyer concerned
products of point counts. Their asymptotic conjecture preceded
the modern formulation by the order of vanishing of an \(L\)-function
\cite{BSD1,BSD2,Birch}. That asymptotic gives a natural linchpin,
provided its extra strength is stated explicitly.

\subsection{Comparing finite-field and rational point counts}
Fix \(A,B\in\Z\) with
\(\Delta=-16(4A^3+27B^2)\ne0\). For primes \(p\nmid\Delta\), put
\[
 N_p=1+\#\{(x,y)\in\{0,\ldots,p-1\}^2:
                      y^2\equiv x^3+Ax+B\pmod p\}.
\]
For \(x=u/v\in\Q\) in lowest terms, \(v>0\), define
\(H(x)=\max(|u|,v)\), and for \(X\ge1\) set
\[
 M_{A,B}(X)=1+
  \#\{(x,y)\in\Q^2:y^2=x^3+Ax+B,\ H(x)\le X\}.
\]
The added \(1\) counts the point at infinity.

\begin{linchpin}[A point-count product]\label{lp:bsdproduct}
For every such pair \(A,B\), there is a real constant \(C_{A,B}>0\)
such that
\begin{equation}\label{eq:bsdproduct}
 \prod_{\substack{p\le X\\p\nmid\Delta}}\frac{N_p}{p}
       \sim C_{A,B}\,M_{A,B}(X)^2
       \qquad(X\to\infty).
\end{equation}
\end{linchpin}

\status{Open. This is a stronger conjectural formulation implying
the rank part of BSD for every elliptic curve over \(\Q\), and
also the Riemann hypothesis for each of its \(L\)-functions.
It is not known to follow from the modern rank conjecture alone.}

For the elliptic curve \(E:y^2=x^3+Ax+B\), let
\(r=\rank E(\Q)\). Mordell--Weil and the canonical height give,
unconditionally,
\begin{equation}\label{eq:heightcount}
 M_{A,B}(X)\sim c_{A,B}(\log X)^{r/2},
 \qquad c_{A,B}>0.
\end{equation}
Indeed, modulo torsion the rational points form a lattice of
rank \(r\), and the canonical height is a positive definite
quadratic form. The difference between \(\log H(x)\) and twice
the canonical height is bounded. Counting lattice points in
expanding ellipsoids proves \eqref{eq:heightcount};
see \cite[Chapter VIII]{Silverman}. When \(r=0\), the count is
eventually the size of the torsion group, so the same assertion
holds with exponent zero.

Consequently \eqref{eq:bsdproduct} is equivalent to the historical
product asymptotic
\[
 \prod_{\substack{p\le X\\p\nmid\Delta}}\frac{N_p}{p}
       \sim C'_{A,B}(\log X)^r,\qquad C'_{A,B}>0.
\]
Omitting finitely many local factors changes only the constant.
Goldfeld proved that such an asymptotic forces the exponent to be
\(\ord_{s=1}L(E,s)\), and forces \(L(E,s)\ne0\) for \(\Re s>1\)
\cite{Goldfeld}. Modularity of elliptic curves supplies the
analytic continuation needed here \cite{BCDT}. Conrad gives the
precise implication and analyzes the stronger convergence
requirement \cite[Theorems 1.1 and 1.3]{Conrad}.
The functional equation then gives the elliptic-curve Riemann
hypothesis. Combining the equality of exponents with
\eqref{eq:heightcount} gives the rank conjecture.

The constant in \eqref{eq:bsdproduct} is unspecified.
Thus this statement does not by itself express the refined
BSD formula involving the regulator, periods, local factors,
and the Tate--Shafarevich group. It is stronger in its analytic
convergence assertion, while its stated arithmetic conclusion
is the rank equality. These are separate comparisons of strength.

\subsection{Rational right triangles}
For positive integers \(c,d,m\), let
\[
 R_{c,d}(m)=\#\{(x,y,z)\in\Z^3:x^2+cy^2+dz^2=m\}.
\]
All signs and zero coordinates are included.

\begin{linchpin}[A counting test for rational triangles]\label{lp:tunnell}
Let \(n\) be a positive squarefree integer. There are
\(u,v,w\in\Q_{>0}\) such that
\[
 u^2+v^2=w^2,\qquad uv=2n
\]
if and only if
\[
 \begin{cases}
 R_{2,8}(n)=2R_{2,32}(n),&n\text{ odd},\\
 R_{4,8}(n/2)=2R_{4,32}(n/2),&n\text{ even}.
 \end{cases}
\]
\end{linchpin}

\status{The implication from a triangle to the count equality is
unconditional. The converse follows from the rank conjecture
for the curves \(E_n:y^2=x^3-n^2x\), by Tunnell's theorem
\cite{Tunnell}. The full biconditional remains a conditional
downstream statement, not a theorem proved here.}

A rational triangle of area \(n\) exists exactly when
\(E_n(\Q)\) has positive rank. The elementary correspondence sends
a rational point with \(y\ne0\) to side lengths
\[
 \left|\frac{x^2-n^2}{y}\right|,\qquad
 \left|\frac{2nx}{y}\right|,\qquad
 \left|\frac{x^2+n^2}{y}\right|.
\]
Conversely, from a triangle one obtains
\(x=n(u+w)/v\), \(y=2n^2(u+w)/v^2\).
The usual torsion calculation for \(E_n\) completes the
positive-rank equivalence.

Tunnell identifies the vanishing of the relevant difference of
representation counts with \(L(E_n,1)=0\), using modular forms of
weight \(3/2\) and the central-value formula of Waldspurger
\cite{Tunnell,WaldspurgerHalf}.
For the unconditional direction one also needs the theorem of
Coates--Wiles for elliptic curves with complex multiplication
\cite{CoatesWiles}: if \(L(E_n,1)\ne0\), then \(E_n(\Q)\) is finite.
Each \(E_n\) has complex multiplication by \(\Z[i]\).
Thus a triangle gives positive rank, hence \(L(E_n,1)=0\), and
then the count equality. This dependency is explicit in
\cite[p.~325]{Tunnell}. In the other direction, the count equality
gives \(L(E_n,1)=0\); rank BSD then gives positive rank and a triangle.
More precisely, together with these established results,
Statement \ref{lp:tunnell} is equivalent to the assertion
\[
 \rank E_n(\Q)>0\quad\Longleftrightarrow\quad L(E_n,1)=0
\]
for this family. It distinguishes rank zero from positive rank;
it does not identify an arbitrary positive rank with the
order of vanishing.

\section{\texorpdfstring{\(\mathsf P\ne\mathsf{NP}\)}{P is not NP} by polynomial local updates}
\label{sec:pnp}

We use one-dimensional cellular automata because they are
computationally universal, with polynomial time overhead for
simulation by and of Turing machines \cite{Smith,NearyWoods}.
This preserves the distinction between polynomial and nonpolynomial
time required here. ``One-dimensional'' refers to the line of cells;
the local update need not be a linear function. Allowing the finite
local rule to vary makes the input convention simple. The reduction
below gives the polynomial simulations explicitly.

Fix a prime \(p\ge7\) and a polynomial
\(F\in\F_p[X,Y,Z]\) with \(F(0,0,0)=0\).
For a sequence \(z_i(t)\in\F_p\), indexed by \(i\in\Z\), define
\begin{equation}\label{eq:ca}
 z_i(t+1)=F(z_{i-1}(t),z_i(t),z_{i+1}(t)).
\end{equation}
This is a cellular automaton on a line, with a common rule at every
position and time.

Let \(G\) be a simple graph on \([n]\), \(n\ge1\), with adjacency
matrix \((e_{uv})\). Start the recurrence with
\[
 \begin{aligned}
 z_0(0)&=3,\\
 z_{(u-1)n+v}(0)&=1+e_{uv}\quad(1\le u,v\le n),\\
 z_{n^2+1}(0)&=4,
 \end{aligned}
 \qquad
 z_i(0)=0\quad\text{at every other position}.
\]
The symbols \(3,4\) mark the input, \(1,2\) encode its bits, and
\(0\) is the blank symbol. A graph is \(3\)-colorable if there is
\(\chi:[n]\to\{1,2,3\}\) with
\(\chi(u)\ne\chi(v)\) whenever \(e_{uv}=1\).

\begin{linchpin}[No uniformly fast local coloring rule]\label{lp:pnp}
There do not exist a prime \(p\ge7\), a polynomial
\(F\in\F_p[X,Y,Z]\) with \(F(0,0,0)=0\), and positive integers
\(c,k\), such that for every \(n\ge1\) and every simple graph \(G\)
on \([n]\), the recurrence above satisfies
\[
 z_0(cn^k)=
 \begin{cases}
 5,&G\text{ is }3\text{-colorable},\\
 6,&G\text{ is not }3\text{-colorable}.
 \end{cases}
\]
\end{linchpin}
\status{Open; equivalent to \(\mathsf P\ne\mathsf{NP}\).
The connection uses established polynomial simulation and the
NP-completeness of graph \(3\)-colorability
\cite{Cook,GJS,Smith}. No additional conjecture is required.}

Suppose the statement is false. The fixed rule uses a fixed finite
field, so one update takes constant time in a conventional model
of computation. At time \(T\), only an interval of
\(O(n^2+T)\) cells can have been affected, because a change
travels at most one position per update and an all-zero
neighborhood stays zero. Simulating \(T=cn^k\) steps takes
\(O(T(n^2+T))\) time. The rule therefore decides \(3\)-colorability
in polynomial time, and NP-completeness gives
\(\mathsf P=\mathsf{NP}\).

Conversely, assume \(\mathsf P=\mathsf{NP}\).
Take a deterministic polynomial-time procedure for graph
\(3\)-colorability. It can be implemented on a one-tape Turing
machine with a left end and polynomial overhead. Encode each tape
square by its symbol, together with a state marker if the head is
present. The initial symbol \(3\) encodes both the left-end marker
and the head in its initial state at position \(0\). The machine
preserves the left-end marker; after the head leaves, that square
retains a distinct unheaded marker state. Assign distinct labels
at least \(7\) to all additional encoded states.
The next state of a square depends only on it and its two
neighbors: the head moves by at most one square. This is a
nearest-neighbor cellular automaton with a fixed finite alphabet.
After the decision, return the head to the marked initial square
and write \(5\) or \(6\). Make these output states absorbing, as
specified below, so that the answer persists until the prescribed
time. These operations still take polynomial time. The prescribed
input is a delimited adjacency matrix, whose length is
\(n^2+2\), so suitable \(c,k\) work for every \(n\).

Choose a prime \(p\) large enough to encode all states, reserving
\(0,\ldots,6\) for the specified symbols. Extend the local rule
\(f\) to unused states, requiring
\[
 f(a,5,b)=5,\qquad f(a,6,b)=6
 \quad\text{for all }a,b\in\F_p.
\]
Apart from these requirements and the blank transition below, the
extension is arbitrary. Every function
\(f:\F_p^3\to\F_p\) is polynomial:
\[
 F(X,Y,Z)=\sum_{a,b,d\in\F_p} f(a,b,d)
        \delta_a(X)\delta_b(Y)\delta_d(Z),\qquad
 \delta_a(X)=1-(X-a)^{p-1}.
\]
Choose the blank transition to be \(f(0,0,0)=0\).
This gives a polynomial satisfying all the requirements that
Statement \ref{lp:pnp} denies.

The uniformity lies in the order of the quantifiers: \(p,F,c,k\)
are chosen once for all graphs. Nothing depends on a separate
circuit chosen for each input size. The recurrence is a model
of computation, but its entire definition is the single
polynomial update \eqref{eq:ca}. Polynomial universality is also
known for a fixed small rule such as Rule 110 \cite{NearyWoods};
using that rule would move additional complexity into the
input encoding without simplifying the present statement.

\section{Theorems that already have elementary statements}
\label{sec:coloring}

Two results obtained by large satisfiability computations need no
substantial reformulation. Their statements make clear that the
length of a proof and the complexity of its conclusion are
different matters.

\begin{linchpin}[Boolean Pythagorean triples]\label{lp:bpt}
Every map \(\chi:[7825]\to\{0,1\}\) has positive integers
\(a,b,c\le7825\) such that
\[
 a^2+b^2=c^2,\qquad \chi(a)=\chi(b)=\chi(c).
\]
There exists a map \(\chi:[7824]\to\{0,1\}\) with no such triple.
\end{linchpin}
\status{A theorem of Heule--Kullmann--Marek \cite{HKM}.
This is the original finite threshold theorem, used as its own
linchpin. It implies the corresponding assertion for every
two-coloring of the positive integers.}

A formulation only about the infinite set of positive integers
would omit the exact threshold. The finite statement includes
both the obstruction and its sharpness.

\begin{linchpin}[The fifth Schur number]\label{lp:schur}
There exists a map \(\chi:[160]\to\{1,2,3,4,5\}\) for which no
\(x,y,z\in[160]\) satisfy
\[
 x+y=z,\qquad \chi(x)=\chi(y)=\chi(z).
\]
Every map \(\chi:[161]\to\{1,2,3,4,5\}\) has such a triple.
\end{linchpin}
\status{The theorem \(S(5)=160\), proved by Heule \cite{Heule}.
It is already an elementary linchpin statement.}

The variables \(x,y,z\) need not be pairwise distinct; in
particular \(x=y\) is allowed. This convention is essential
to the definition of the Schur number. The first assertion is
a finite witness, and the second is a finite universal claim.
The computations in \cite{HKM,Heule} produce checkable
certificates. In a formal audit one must also connect the
coloring statement to the encoded satisfiability problem and
verify the certificate checker. A large certificate does not
remove this semantic obligation.

\section{Using the linchpins}

The examples separate three questions. Is the statement easy
to understand? What is its mathematical relation to the source
theorem? Does the particular formal proof test the mathematics
that the auditor intended to test? A good answer to the first
question does not settle the other two.

Equivalent formulations offer the strongest protection against
an accidental loss of content. The Kepler and Poincar\'e
examples illustrate two different mechanisms: a packing can
be inserted into a periodic configuration, and an arbitrary
three-manifold can be represented by integer equations.
The hypersurface example requires a much deeper bridge.
Its elementary counting statement retains the full Riemann
hypothesis over finite fields only because Scholl's theorem
is part of the connection.

Downstream statements may be more convenient, but they require
an explicit decision about how much of the source is being
tested. The six-entry rearrangement statement does not
reconstruct CFSG. Twelve-square counts test an application of
the unitary fundamental lemma. The weighted filling statement
has a published proof route through Almgren regularity, yet
may permit a bypass. These qualifications are part of the
specification of an audit.

A formal development should expose the chosen statement, its
definitions, its premises, and the bridge that invokes the
source theorem. A human should be able to read that interface
without reconstructing the entire development. If a successful
proof leaves the intended source untouched, the appropriate
response is to reconsider the linchpin. The objective remains
the audit of mathematics, rather than the preservation of a
particular list of statements.

\medskip
\noindent\textit{AI statement.} 
ChatGPT-6 Astra generated this document on October 16, 2026 at the prompting of Thomas Hales.

\end{document}